\documentclass[11pt]{article}
\pdftrailerid{}
\newcommand{\mapdelim}[2]{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\mapdelim{parenleft}{0028}\mapdelim{parenright}{0029}
\mapdelim{bracketleft}{005B}\mapdelim{bracketright}{005D}
\mapdelim{braceleft}{007B}\mapdelim{braceright}{007D}
\mapdelim{floorleft}{230A}\mapdelim{floorright}{230B}
\mapdelim{ceilingleft}{2308}\mapdelim{ceilingright}{2309}
\mapdelim{slash}{002F}\mapdelim{radical}{221A}
\pdfglyphtounicode{summationtext}{2211}\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraltext}{222B}\pdfglyphtounicode{integraldisplay}{222B}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Faster range mode queries in linear space},pdfauthor={},pdfcreator={},pdfproducer={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\allowdisplaybreaks[1]
\newcommand{\lean}[1]{\ifmmode\text{\normalfont\small\ttfamily\detokenize{#1}}\else{\small\ttfamily\detokenize{#1}}\fi}
\newcommand{\lgx}{\log_2}
\newcommand{\pk}{\operatorname{peak}}
\newcommand{\fr}{\operatorname{freq}}

\title{Faster range mode queries in linear space}
\author{}
\date{\vspace{-1.5em}December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a deterministic linear-space index for exact online range mode.
On an array of $n$ word keys it returns a most frequent key of any
nonempty interval in $O(\sqrt{n\log\log n}/\log^2 n)$ worst-case time.
Direct construction takes $O(n^{3/2}\log^2 n/\sqrt{\log\log n})$
time and linear working space. The construction groups intervals
by the frequency they can attain. A block containing a winning key
supplies a third list that shortens the search through two lists of
candidates. A proof in Lean covers fixed finite word RAM programs,
including construction, temporary storage and repeated queries.
\end{abstract}

\section{Introduction}
Suppose a table gives a mode between every two cuts of an array. A query can use the table for the
part between cuts and inspect the two ends. Halving the distance
between cuts halves the cost of this inspection, but quadruples the
number of entries. Our aim is to make the distance much smaller than
the square root of the array length while retaining linear space.

Write $L=1+\lfloor\lgx n\rfloor$ and $J=1+\lfloor\lgx L\rfloor$.
An interval $[l,z)$ has $0\le l<z\le n$ and consists of positions
$l,\ldots,z-1$. This is $[l+1,z]$ in inclusive one-based notation.
Any key attaining the maximum multiplicity is a correct answer.
Each answer is required before the next request is revealed.

\begin{theorem}\label{thm:main}
There are two fixed deterministic word RAM programs and a scale
$B=B(n)=\Theta(\sqrt{nJ}/L^2)$ with the following guarantees for
every $n\ge1$ and every array of $n$ unsigned $20L$-bit keys.
Construction takes $O(n^2/B)$ instructions and $O(n)$ words in total.
The retained index has at most $16385n$ words. Each online range
mode query takes $O(B)$ instructions and $O(B)$ scratch words in
the worst case, preserves every retained word throughout and restores
the entire memory on return.
\end{theorem}

All constants are absolute. They are very large. Compared with the $O(\sqrt{n/L})$ query bound of Chan et al.~\cite{chan},
the new bound is smaller by a factor of order $L^{3/2}/\sqrt J$
at the same linear space. The query estimate still has exponent
$1/2+o(1)$. In particular, it leaves open a fixed power saving
with linear space.

\subsection{Previous bounds}
Table~\ref{tab:history} compares static indices for unrestricted
arrays. The construction column records sufficient bounds at the
indicated space point. We distinguish a simple implementation from
a theorem specifying only space and query time.

\begin{table}[ht]
\centering
\caption{Exact online queries in $O(n)$ words. Times are upper
bounds with $O$ suppressed. The first two construction times use block sweeps.}\label{tab:history}
\begin{tabular}{@{}llcc@{}}
\toprule
Year & Method & Query & Construction\\
\midrule
2003/05 & Krizanc, Morin and Smid \cite{kms}, binary search
 & $\sqrt n\,L$ & $n^{3/2}$\\
2011 & Durocher and Morrison \cite{dm} & $\sqrt n$ & $n^{3/2}$\\
2012 & Chan et al.~\cite[Thm.~7]{chan} & $\sqrt{n/L}$ & see text\\
 & Theorem~\ref{thm:main} & $\sqrt{nJ}/L^2$ & $n^{3/2}L^2/\sqrt J$\\
\bottomrule
\end{tabular}
\end{table}

With $\Theta(\sqrt n)$ blocks, sweep from each starting cut, updating
counts after compressing keys to ranks. This constructs a table of
interior modes and frequencies in $O(n^{3/2})$ time. Binary search
in occurrence lists scores each end candidate in $O(L)$ time.
Predecessor structures give the $O(\sqrt n\,J)$ variant discussed
in \cite{chan}. Occurrence ordinals allow constant-time tests against
a running count, yielding the second row. Theorem~7 of \cite{chan}
uses $O(n+s^2/\ell)$ words for word length $\ell$ and $O(n/s)$
query time. Take $s=\lceil\sqrt{n\ell}\rceil$ and $\ell=\Theta(L)$.
That theorem states no construction bound. A separate proof of this query rate in our model, \lean{Concrete.benchmark},
has construction time $O(n^{3/2}\sqrt L)$. It uses a different
representation. Our own construction time is polynomial and larger
than that benchmark's guarantee.

The reduction in \cite[Thm.~10]{chan} charges preprocessing.
For Boolean matrices of order $m$, encode rows by permutations
with the set last, then columns by permutations with the set first.
For a nonempty row and column, take the interval from the row set
through the column set. Complete intervening permutations contribute
equally. Precisely the intersection elements get two extra copies,
if any. Membership tests on the returned key decide the entry even
with ties. Empty sets can be handled directly. With preparation $P$
and query time $T$ the resulting time is
$O(m^2+P(2m^2)+m^2T(2m^2))$. This gives no unconditional
query lower bound for arbitrary $P$. The present index uses algebraic
products. For another distinction, di Gravina~\cite{batch} gives
a deterministic $O((n+q)^{1.3945})$ bound for a batch of $q$ requests.
Its restricted products depend on which entries the batch requests.
Dividing by $q$ does not give a worst-case online guarantee.

\subsection{Model and proof plan}
\paragraph{Machine.}
A program is a finite list. It has literal register indices and branch
targets, indirect memory, unsigned comparison with branch, loads of
constants, loads and stores of data, and two-operand arithmetic and
bit operations. Results are reduced modulo $2^{20L}$. Shifts by at
least the width give zero. Division by zero returns zero and remainder
by zero returns the dividend. Each instruction costs one, including
the final halt. Running out of code is not a halt. The constructor
starts with $n$ in register zero and $A$ at addresses $0,\ldots,n-1$.
The remaining data are zero. It returns a length $s$ in register zero.
The query starts with registers $(n,l,z,s)$ and the constructor's
entire memory, zero beyond the first $s$ words. All other registers are reset. Its answer
is a key in register zero. The length itself costs one retained word.
The arithmetic instructions are addition, subtraction, multiplication,
unsigned quotient and remainder, Boolean AND, OR and XOR and logical
shifts. Even temporary registers hold words. Code is fixed finite
control, with no indirect addressing of instructions or registers.
An instruction literal is reduced to a word on loading. The length
header counts in addition to the retained prefix. Only the four
argument registers need to be supplied at a query. Resetting the
other registers used by fixed code costs at most a constant. The
zero tail at first use is provided by the constructor, and each
invocation leaves it ready for the next one.

The proof has three parts.
First we tabulate only the first $2B$ increases from each fine cut.
If these run out, a winner is globally frequent. Several coarser
grids then reduce the problem to finding a frequent winner occurring
in one specified block (Sections~\ref{sec:fine} and~\ref{sec:levels}).
Second, group the fine cuts into anchors. A popular candidate
relation can be searched with linear forms, and a sparse remainder
admits two short lists. Intersecting these with the specified block
is the reason the grids can be chosen so fine
(Sections~\ref{sec:anchors}--\ref{sec:filters}).
Finally we show how to produce all of the tables, including the
choices shared across requests, and account for word operations
(Sections~\ref{sec:build} and~\ref{sec:ram}).

\section{Fine cuts and the two ends}\label{sec:fine}
Write $\fr(y;l,z)$ for the number of copies of $y$ and $\pk(l,z)$
for their maximum, taken as zero on an empty interval.
We first describe the large-input branch.
The scale below is fixed before seeing the keys.
Let $f$ be a positive integer constant, and set
\begin{align*}
 N&=2^L,& r&=\lfloor\lgx(L/f)\rfloor,& t&=2^r,\\
 u&=1+\lfloor\lgx r\rfloor,& v&=r-u,& w&=2^v,\\
 b&=\lfloor (L-3r-v)/2\rfloor,& B&=2^b,& Q&=N/B.
\end{align*}
Hereafter $w$ denotes a sampling length. All RAM words have $20L$ bits.
For the specific connection to the layers, take $c=\lean{Bulk.standard}$,
$f=16384\,\lean{Bulk.Core.unit}(c)$, $k=32f$ and require
\begin{equation}\label{eq:cut}
 L\ \ge\ H=2f\big(256+k+(2k^k)^{2^k}\big).
\end{equation}
The core is the fixed plan
$(0,64,0)$ in \lean{BulkPlan.lean}. Its unit can be specified
entirely with integers. Put $m=2^{1027}-1$, $X=1027+m$,
$Y=2m$, $g_0=2(X+Y+1)$, $h_0=256g_0$ and
$R_0=(m+1)2^m4^m+2^{m+1}4^{m+1}$. Then the unit is
\[
 8g_0\big((X+Y+1)h_0+((X+Y+2)h_0-32g_0)R_0^{h_0}\big).
\]
The finite range $L<H$ is handled in Section~\ref{sec:ram}.
\begin{lemma}\label{lem:scale}
Put
\[
 U=Bt^3w,\qquad V=Q/(t^3w),\qquad W=QV.
\]
Then $n<N\le2n$, $UV=N$, $V\in\{B,2B\}$ and $N\le W\le4n$.
With $D_0'=8(2f)^4$ one has
$B^2L^4\le D_0'nJ$ and $B=\Theta_f(\sqrt{nJ}/L^2)$.
\end{lemma}
\begin{proof}
The bit length gives the first inequality. Since $ft\le L<2ft$,
$t=\Theta_f(L)$. We have $r<2^u\le2r$, so $w=t/2^u$ and
$rw\le t\le2Jw$. In particular $w=\Theta_f(L/J)$.
The cutoff gives $r\ge128$, $8u+4\le r$ and $L\le t^2$.
Indeed $L/f\ge2(2k^k)^{2^k}$ implies the first and $t\ge 2f$.
For the second use $8(a+1)+4\le2^a$ for $a\ge7$ by induction
with $a=\lfloor\lgx r\rfloor$. Thus $v\ge0$ and $L\ge3r+v$.
Writing $L=2b+3r+v+e$ with $e\in\{0,1\}$ gives $V=2^eB$
and $W=2^eN$. Now $WB^2t^3w=N^2$ and
$L^4\le(2f)^4t^4\le2(2f)^4Jt^3w$. Use $W\ge n$ and $N\le2n$
for the finite bound. Finally $B^2=N/(2^et^3w)$ proves both
directions of the asymptotic assertion.
\end{proof}
Put $Z=2^t$. The choice of $f$ and $L\ge ft$ give
$b\ge1024\,\lean{Bulk.Core.unit}(c)\,t$. In particular
$Z^{1024}\le B$, $L\le t^2\le Z$ and $U\le Q$.
We will use $t^9\le Z$, which follows from $9r\le2^r$.

\paragraph{Interior.}
Set $i=\lfloor l/B\rfloor+1$ and $j=\lfloor z/B\rfloor$.
Use $[a,d)=[iB,jB)$ when $i\le j$ and $[l,l)$ otherwise.
In both cases $0\le a-l\le B$ and $0\le z-d\le B$.
Even a left endpoint on a cut loses one block if possible.
Set $x=\pk(a,d)$. Call a query saturated if $x\ge2B$.
\paragraph{Occurrence lists.}
Sort the positions by key, breaking ties by position. The list of
occurrences of a key starts at the number $a_p$ of keys strictly
smaller than $A[p]$, counted with multiplicity. Let $h_p$ be the
number of earlier occurrences of $A[p]$.
The retained words are given below. The coordinates in the last two
rows use a row base $p_i=6n+3iB$.

\begin{center}
\begin{tabular}{ll}
\toprule
Address & Data\\
\midrule
$p$ & $A[p]$\\
$n+p$ & $a_p$\\
$2n+a_p$ & length of the occurrence list\\
$3n+p$ & $h_p$\\
$4n+a_p+h_p$ & $p+1$\\
$5n$ & $B$\\
$p_i+h$, $0\le h<2B$ & position of the rise from $h$ to $h+1$, if attained\\
$p_i+2B$ & $\pk(iB,n)$\\
\bottomrule
\end{tabular}
\end{center}

A stable radix sort starts in position order. At bit $e$ copy first
the positions with bit zero and then those with bit one, preserving
order in both scans. Induction gives order by the residue modulo
$2^{e+1}$, with ties still in position order. The $20L$ passes cover
the entire key. On scanning sorted slots $k$, reset the base to $k$
at a new key. The ordinal at this slot is $k-a_p$. Writing the
provisional length $k+1-a_p$ each time leaves the exact length on the
last occurrence. The two temporary position arrays start at $48n$
and $52n$. Each has $n$ entries. The procedure uses only comparison,
shifts and arithmetic on positions in addition to word transfers.
No sentinel key is required.

\paragraph{Two constant-size tests.}
At position $p$ and threshold $h$ the forward test asks whether
the occurrence of ordinal $h_p+h$ exists and its stored position
plus one is at most $z$. This is equivalent to
$\fr(A[p];p,z)>h$ for $p<z$. The backward test asks whether
$h\le h_p$ and the stored position plus one for ordinal $h_p-h$
is greater than a left bound $a$. This is equivalent to
$\fr(A[p];a,p+1)>h$ for $a\le p$. These follow by indexing a
strictly increasing list. The length and ordinal tests precede
the possibly invalid loads.

\begin{lemma}[First increases]\label{lem:rise}
Fix $i<Q$, set $s=iB$, and scan positions $p=0,\ldots,n-1$.
Maintain $h=\pk(s,p)$. Before updating $h$, write $p$ to
$p_i+h$ if $h<2B$. Increase $h$ by one exactly if $p\ge s$
and the backward test at threshold $h$ succeeds with left bound $s$.
After the scan store $h$ at $p_i+2B$.
For each $g<\min(2B,\pk(s,n))$, the saved entry $y$ at $p_i+g$
satisfies, for all $d\le n$,
\[
 y<d\quad\Longleftrightarrow\quad g<\pk(s,d).
 \qquad
 y<d\ \Longrightarrow\ \fr(A[y];s,d)\ge g+1.
\]
\end{lemma}
\begin{proof}
Before $s$ the count is zero. At or after $s$ only the appended
key can increase its frequency and its increase is one.
Thus the backward test gives exactly the new peak. At a rise from
$g$ the current position is written and will never be overwritten,
since the peak never decreases. Earlier speculative writes to that
slot were harmless. Consequently $\pk(s,y)=g$,
$\pk(s,y+1)=g+1$ and the key at $y$ attained the latter.
Monotonicity in the right endpoint proves both assertions. The
proof also covers rows starting past the end, which have no rises.
\end{proof}

The intervals of addresses $[p_i,p_i+3B)$ are disjoint, and
$2B<3B$. Their end is at most $6n+3QB\le12n$. Retain all $12n$
words, including unused slots and gaps. The table therefore describes
a single bounded memory. No separate pointer is used per row.

\paragraph{Dispatch.}
For $i>j$ take the empty interval and the pair $(0,0)$.
Otherwise $j<Q$ since $z<N$. For $g=0,\ldots,2B-1$ test
$g<\pk(iB,n)$ before reading the rise slot. If that test holds and
the position $y$ is below $jB$, install $(A[y],g+1)$.
Initially the pair is $(0,0)$. Lemma~\ref{lem:rise} proves that
the final pair $(y_*,h_*)$ satisfies
\begin{equation}\label{eq:report}
 h_*=\min(2B,x),\qquad \fr(y_*;a,d)\ge h_* .
\end{equation}
In particular equality at the cap invokes the frequency layers.
\begin{lemma}[Two scans]\label{lem:fringe}
Given $l\le a\le d\le z$, a key and its exact interior peak
(including a dummy key at zero) suffice to answer the query in
$O(1+a-l+z-d)$ instructions using the occurrence lists.
\end{lemma}
\begin{proof}
Start with that pair. Scan $p$ in $[l,a)$ with the forward test
to $z$ and then in $[d,z)$ with the backward test from $l$.
If the test at the current count succeeds, install $A[p]$, increase
the count and retry at the same position. Otherwise advance.
The count only increases, and the installed key always has at least
that count in the full interval. A key present on the left is tested
at its first occurrence, where the forward test measures its full
count. A key present on the right is tested at its last occurrence
with the same property. Keys on neither side have count at most the
initial peak. This proves the final maximum, including ties.
It is positive since $l<z$, so the key belongs to the query.
Every successful test spends one of at most $a-l+z-d$ increases,
since adding that many positions increases the maximum by at most
that amount. Every other test advances a position. Each test and
update has a fixed instruction bound.
\end{proof}
\paragraph{Example.}
For illustration only, use $B=2$ and
\[
\begin{array}{c|cc|cc|cc|cc|cc}
\text{position}&0&1&2&3&4&5&6&7&8&9\\
\hline
A&b&a&a&b&a&c&a&a&b&c
\end{array}
\]
On $[1,9)$ the interior is $[2,8)$. Its row starting at 2
first attains counts $1,2,3,4$ at positions $2,4,6,7$.
The cap is attained, so the interior is submitted to the layers.
They return $a$ with count four. Position 1 raises that count to
five. On $[1,7)$ the interior is $[2,6)$, the count two is
uncapped, and the end scans give four copies of $a$. This example
illustrates the dispatch rule independently of the size cutoff.

\section{Frequency layers}\label{sec:levels}
Order distinct keys by nonincreasing global count, break ties by the
fixed order of the construction, and keep the first $U$, with zero
padding. A missing coordinate has score zero even if zero is a real
key. Write $P(k,j)$ for the prefix count at cut $jB$, truncating at
$n$. For $i\le j$ the score of coordinate $k$ is
$P(k,j)-P(k,i)$. If a key has multiplicity $y$ on a subinterval
and $n<my$, its rank is strictly below $m$ in zero-based numbering.
Otherwise at least $m$ distinct keys have count at least $y$,
contradicting the total mass bound.

The array \lean{Fine.data} is the concatenation of three regions.
\begin{enumerate}
\item Store $U$ keys.
\item Store the flattened prefix matrix using
\lean{Sweep.Four.writeRows}. The number of pages is $p=UQ/t^4$,
an integer. The allocated length is $1+2^tt+p+12n$.
\item Store the layer offsets and bodies in \lean{Band.Stack.write}.
There are $u+1$ offsets, one per body, each measured from the end
of the offset table. Each body has a capped path followed by the
data for the block procedure below.
\end{enumerate}
The first two parts permit constant-depth scoring. To see this,
concatenate the $Q$ entries of each row after adding its predecessors'
final totals. The missing last entry of a row is the start of the
next one. The final sentinel is the total mass, at most $n$.
This gives a monotone sequence extended constantly at the end.

\begin{lemma}[Four refinements]\label{lem:jumps}
The page directory recovers $P$ for every coordinate and every cut,
including the zero and constant extensions. All values stored in the
first two regions, including padding, are nonnegative and below
$2^{20L}$.
\end{lemma}
\begin{proof}
For a monotone sequence $F$ with last value $m$, retain every $t$th
entry as a coarser sequence. Within a block let the first value be
$y$ and the next block's first value $y'$. For each integer $h$
in $[y,y')$ store the owner block, the $t$-bit mask of strict
increases and a payload. The payload at $y+r'-1$ for $r'\ge1$
is the value after the $r'$th increase when it exists. These
payloads fit, since there are at most $y'-y$ increases.
An unused payload can use a value of the sequence. The owner is
found at construction by the first coarse value strictly exceeding
$h$, minus one. When looking up an entry, start from its coarse
value $y$. If $y=m$ or the owner at $y$ differs, the block is
constant and the answer is $y$. Otherwise count the increases
strictly before the requested position by the common $2^t$ by $t$
table. A positive rank selects the corresponding payload and zero
gives $y$. Repeating four times leaves $p$ top entries and four
arrays of triples of length $m\le n$. Subtract the row start and
use the sentinel for the end. This is \lean{Sweep.Four.get_eq}.

Every sampled value and payload is bounded by $n$, each mask is
below $2^t$ and each tabulated weight is at most $t$. Even on
unused indices an owner is bounded by the number of blocks on
its level, at most $UQ\le N^2$. The inequality $U\le Q$
follows from $V\ge B$. Since $t\le L$, these bounds fit the
word. The actual last triple array is extended to fill the
allocation. Its owner is still bounded by the search limit and
its payload is still a sequence value. Each key comes from the
input or is zero. The stronger all-address magnitude proofs for
these functions are \lean{Fine.tier}, \lean{Fine.jump} and
\lean{Fine.directories}.
\end{proof}

\subsection{What a block procedure has to find}
Write $D=Btw$. For $0\le s\le u$ let
\[
 \rho_s=t/2^s,\quad q_s=Q/\rho_s,\quad F_s=Vt^2/4^s,
 \qquad D_s=\begin{cases}8D4^s&s<u,\\ U&s=u.\end{cases}
\]
The coarse cuts on level $s$ have spacing $B\rho_s$.
These are exact integer divisions, and $\rho_u=w$.
The inequality $8u+4\le r$ gives $4\cdot4^s\le t$, whence
$F_s\ge4Bt$. Also $D_s\le U$, $D F_0=N$ and $D_s F_s=8N$
for $s<u$.

For an interval between fine cuts, a block procedure at level $s$
returns a key with a certified lower bound on its count. Let $y$ be
the interval peak. The \lean{Band.Wins} property used here consists
of the following two guarantees.
\begin{enumerate}
\item If $n<D_s y$ and some winning key occurs anywhere in the
specified coarse block, the returned count reaches $y$.
\item On level $u$, if $n<Dy$, the count reaches $y$ independently
of the block.
\end{enumerate}
The occurrence in the first condition may be outside the scored
interval. This matters when replacing a fine interval by an inward
coarse interval.

\paragraph{Capped paths.}
For a threshold $a=1,\ldots,F_s$ take, at each starting
cut, the first ending cut attaining $a$, with a sentinel at the
right. The cuts used as query endpoints have numbers below $q_s$,
so the sentinel $q_s$ suffices. Removing a prefix cannot give an
earlier attainment. Hence each threshold gives a nondecreasing
sequence with total variation at most $q_s$. Binary search over
thresholds with this test gives the capped peak and, when positive,
its first attaining end in $O(L)$ time.

Here is the packing argument for constant-time access. Group $t$
successive values with base their minimum. Let $\Delta$ be the change to the next base, using the sentinel at the end. Take
$e=1+\lfloor\lgx\max(1,\lfloor\Delta/t\rfloor)\rfloor$.
Then $2^e>\Delta/t$ and $te\le t+\Delta$. Write the differences
from the base as low $e$ bits and high parts $h_j$. Set bits at
$j+h_j$ for $0\le j<t$ in a $2t$-bit word. These positions are
strictly increasing. A table indexed by mask and ordinal recovers
$h_j$ by subtraction. Put low parts with the same $j\bmod e$ in
one word, using at most $t+e$ bits. Across groups the sum of $e$
is at most $2q_s/t$. Thus four fields per group (base, width,
mask and offset) and two words per group on average for low parts
suffice. The selector table takes $2^{2t}t$ words.

\subsection{Why two layers suffice}
\begin{lemma}\label{lem:three}
Let $x$ be the peak on an interval between fine cuts.
A layer returns a valid lower bound with a key. It attains $x$
if $x\le F_s$ and $n<D_sx$, or if $s=u$ and $n<Dx$.
\end{lemma}
\begin{proof}
Call the block procedure on the original interval with its left
and right end blocks. At the right end use the block containing
the preceding position, with subtraction saturated at zero.
For the third call take the inward coarse interval by the same
cut rule as in Section~\ref{sec:fine}. Its path supplies its peak capped at
$F_s$ and the first right cut attaining that value from the new
left cut. Score the contained interval up to this first cut,
specifying the block ending there. A zero value may use an empty
interval. The path specification is \lean{Ladder.Span.seek_ok}.
Take the largest certified count. Counts on contained intervals
are valid lower bounds on the original one.
In the unrestricted case on level $u$ the first call suffices.
Otherwise the premise forces $x>0$. If the inward peak is smaller,
some occurrence of a winner has been removed, hence an end block
works. If the inward peak is $x$, clipping preserves it. The first
attaining cut has a winner in its preceding block, since otherwise
the preceding cut would already attain the same count. The third
call meets the very same rank condition and returns $x$.
\end{proof}

\begin{lemma}\label{lem:pick}
If $n<Ux$, two layer evaluations suffice after one path lookup.
\end{lemma}
\begin{proof}
Let $h$ be the inward peak at level zero capped at $F_0$.
Then $h\le x$, and if $x\le F_0$ then $x\le h+2Bt$.
Choose the least $s<u$ with $F_s\le8h$, defaulting to $u$.
Use layers $s$ and $u$. For $x>F_0$, $Dx>DF_0=N>n$.
Otherwise $x\le F_s$ is immediate when $s=0$, and for $s>0$
we have $4F_s=F_{s-1}>8h$ and $2Bt\le F_s/2$.
For $s<u$, $D_sx\ge D_sF_s/8=N>n$. For $s=u$ use $n<Ux$.
Lemma~\ref{lem:three} proves that the better answer is exact.
The level search takes $O(1+u)$ time by testing the
successive caps from the end. Repeated evaluation of the last
layer when $s=u$ is included.
\end{proof}
For the saturated case $x\ge2B\ge V$, so $Ux\ge UV=N>n$.
Thus the remaining problem is precisely to supply the two block
guarantees in $O(B)$ time.

\section{Anchors and covered coordinates}\label{sec:anchors}
Set $M=Z^{64}$ and partition the $Q$ fine cuts into $G=Q/M$
groups, called anchors. The $g$th group begins at fine cut $gM$.
At that anchor a coordinate is active if its growth from $gM$ to
$(g+1)M$ is at most $M$. The growth summed over coordinates is
at most $BM$, so the other coordinates fit in a list of length $B$.
Scan both endpoint lists, always scoring by actual prefix differences.

\subsection{Four possible differences}
Write $X_g(k)=\lfloor P(k,gM)/M\rfloor$. Within the group, for
active $k$, we have $P(k,i)=MX_g(k)+v_i(k)$ with $0\le v_i(k)<2M$.
Let $C(g,h)$ be the largest $X_h-X_g$ among jointly active
coordinates, or zero if there are none, for $g\le h$. An active
winner has difference at least $C(g,h)-3$. Indeed a deficit of four
would cost $4M$, more than the possible advantage from residuals.
Call $(g,h,k)$ an edge if
\begin{equation}\label{eq:edge}
 X_g(k)+c(g,h,z)=X_h(k),\qquad
 c(g,h,z)=\max(0,C(g,h)-z)
\end{equation}
for some $0\le z<4$. We may include inactive coordinates in
the covering relation.

View each column $h$ as a set of pairs $(g,k)$.
Choose $Z$ reference columns $b_u$ greedily by maximum new
coverage, allowing repetitions. Tag a covered pair with one
$(u,z)$ witnessing \eqref{eq:edge} at $b_u$. Call the rest free. For the covering step alone one
can include $h<g$ by taking the center to be zero there.
Each column has at most $GU/Z$ free pairs, since each greedy
step covered at least its final uncovered degree. Thus at most
$G^2U/(ZB)$ anchor pairs have more than $B$ free edges. At each
such exception store the best palette coordinate for each of
the $M^2$ fine pairs. Even a call without a palette winner gets
a valid lower bound. All later work on free edges can assume the
limit $B$.

\subsection{From a tag to a product}
For each $u,h$ sort coordinates by
$\Delta_{u,h}=X_h-X_{b_u}$, breaking ties by index. Keep ranks and
inverse ranks, in $M^3$ consecutive groups of $E=U/M^3$ ranks.
Fix a tag and residuals $a,b<2M$ at the left and right ends.
On jointly active coordinates in this class the score is
\[
 M\Delta_{u,h}(k)+Mc(g,b_u,z)+b-a.
\]
For each group use a product with $Q$ rows, $Q$ columns and inner
dimension $U$. The left Boolean factor tests activity, tag and
residual $a$ at fine cut $i$. The right one tests activity,
residual $b$ and rank group at $j$. A positive entry counts a
nonempty intersection. Locate the last positive group for each
class, scanning all groups. Evaluate actual scores throughout
the selected group by inverse rank. Group zero is harmless if
all tests fail. By the score formula this finds a key at least as
good as any covered active winner. We need no block test here.

There are $16ZM^2\le Z^{130}$ classes and at most $Z^{322}$
products. The final scans cost $O(Z^{130}E)=O(B)$. The factors
can be read in constant time from the prefix and rank tables.
The next lemma permits indexing all the products at once.

\subsection{Indexing single entries of a product}
\begin{lemma}\label{lem:product}
For the above square output and inner dimension there is an
index with body size at most $3Q^2/2^K$ and single-entry time
$O((K+1)U/2^K)$, where $1024t\le K\le L$.
\end{lemma}
\begin{proof}
We give the details because saving time on a whole matrix need
not save time on a requested entry. The shared multiplication
rule is adapted from \cite[Lemma 2.3]{kl}, following the line
of work in \cite{av}. Write $\kappa=m+1=2^{1027}$ and use
the constants of Section~\ref{sec:fine}. The basic rule multiplies
$R=\kappa 2^m=2^X$ rows by $S=4^m=2^Y$ columns, with inner
dimension two. Extend each row to $(p_0,p_1,0,0)$ and each column
to $(q_0,q_1,-q_0-q_1,-q_0-q_1)$. Denote these arrays locally by
$P',Q'$. For a binary string $a$ and radix-four string $b$ of
length $\kappa$ form
\[
 A_{ab}=\sum_\ell(-1)^{a_\ell}
 P'_{(\ell,a_{-\ell}),b_\ell},\qquad
 B_{ab}=\sum_\ell [a_\ell=0]Q'_{b_\ell,b_{-\ell}}.
\]
A subscript $-\ell$ deletes digit $\ell$. Use all $8^\kappa$
shared products $A_{ab}B_{ab}$. For output $((h,u),v)$, insert
$i=0,1$ at position $h$ of $u$ and $j=0,1,2$ there in $v$.
The six pairs of factors have the form
$x_i+(-1)^ip_j,\ y_j+[i=0]q_j$, as is seen by separating
$\ell=h$. Here $x_i$ can be read at $j=2$ and $y_j$ at $i=1$.
Summing the six products cancels the $x_0q_j$ terms since
$\sum_{j<3}q_j=0$. Subtract the one private product
$(x_0+x_1)\sum_{j<3}y_j$ to obtain the desired dot product.
There are $RS=2^{1024}8^\kappa$ private labels.

\paragraph{Recursion.}
At each step peel one low digit of each outer dimension and one
binary digit of the inner dimension. For each label apply its two
linear forms to the factors on the corresponding groups, leaving
outer dimensions divided by $R,S$ and a halved inner dimension.
Summing the identity over remaining inner positions proves
the entry recurrence. Set
\[
 s_0=\left\lfloor(\lgx U)/\lean{Bulk.Core.unit}(c)\right\rfloor,\quad
 K=8g_0s_0,\quad \tau=g_0K,\quad d=h_0K=256\tau.
\]
The bounds on
$b$ imply the stated range of $K$. Stop a path when it uses $\tau$
shared labels, storing the remaining product, or at depth $d$.
The total stored products occupy at most $Q^2 2^d 2^{-1024\tau}$
cells. Indeed there are at most $2^d$ terminal binary patterns
of shared and private choices, and each shared step contributes
the ratio $8^\kappa/(RS)$. A request follows just six shared
children and one private child. Its leaves number at most
$3072^\tau(1+6/3072)^d\le6144^\tau\le2^{13\tau}$ by weighting
each shared step by $1/3072$ and expanding to depth $d$.
The bound on the binomial factor uses
$(1+1/512)^{256}<2$. A table of subtree sizes by depth and
remaining budget gives offsets, with fixed work per visited node.

\paragraph{Unstored leaves.}
Here a dot product on $z=U/2^d$ lanes is needed. Group $h_0$
successive steps into one linear form. On either side choose
$i=X$ or $Y$. There are $M_0=R_0^{h_0}$ possible forms
$E_v$ on $p=2^{(i+1)h_0}$ entries. Put
$g=2^{16g_0}$, $\lambda=p/g$, $T=\lambda^{M_0}$.
From the unit formula, $id\le\lgx Q$ and
$d+K\lgx T\le\lgx U$. Thus the remaining rows and chunks of
$T^K$ lanes divide exactly. Each chunk has $K$ axes of $pT$
entries each. On axis $e$ take the $e$th low group of row and
inner digits and one digit of the lane number in radix $T$.
This is a permutation of the original factor entries. Applying
the selected form on each axis gives the collapsed row in lane
order, by independence of the digit groups and linearity.

For one axis, label the $T$ lanes by strings of $M_0$ digits
in radix $\lambda$. On a packet $D$ define the parity map
\[
 (PD)_{h,a}=\sum_{v:a_v=0} E_v(D_{a[v\gets h]}).
\]
For a requested $u$ and lane $b$ use $h=b_u$, $a=b[u\gets0]$.
The $u$ term is correct. Every other summand uses a lane with
digit $u$ zero, so it can be subtracted given the $gT$ entries
of this slice. This writes the requested map as $A_u+B_uP$,
with $A_u$ supported on the slice and $B_u$ a selection.

Expand the tensor product on $K$ axes by masks of parity choices.
For a mask of size at least $s_0$, store the tensor applying
$P$ on those axes only. Read selected coordinates there and
zero slices elsewhere. For smaller masks use raw entries, full
axes for parity and slices elsewhere, and apply $B_uP$ directly.
Each stored mask uses at most $1/g^{s_0}=2^{-2K}$ of the raw
volume, so each factor needs at most $QU/2^K$ cells, including
fixed strides for all masks. Together with the stored products
this proves the space claim.

A mask gathers at most $(gT)^K\lambda^{s_0}$ entries per chunk.
Compute offsets with $O(K+1)$ operations per entry and apply the
fixed maps one axis at a time. The volume never increases and
each dot product has constant length. Summing all masks therefore
takes $O((K+1)z2^K g^K\lambda^{s_0})$ operations per row.
Since $(\lgx\lambda)s_0\le16\tau$, the exponential factor is at
most $2^{33\tau}$. Including all leaves costs
$O((K+1)U2^{-210\tau})$, which implies the lemma.
\end{proof}
Consequently even the sum over $Z^{322}$ products is $O(B)$
in query time and $O(W/t)$ in words, using $Q^2=Wt^3w$,
$U=Bt^3w$ and $L\le Z$. Fixed tables and the common size
directory are accounted for below.

\section{Short lists for the remaining coordinates}\label{sec:lists}
Use ordered pairs with at most $B$ free edges. A free edge of
interest is jointly active and has a free physical left pair.
In a row $g$ sample up to $w$ eligible columns. Include the
union of their free edges as a correction list, taking the
coordinates alone. Use a second such list in the transposed
relation. For the sampling argument use dimension $D'=D_s$ on
intermediate levels and $D'=D$ on the last. We may restrict
the correction lists to that dimension.

For a free winning coordinate $k$ in this dimension, compare $X_h(k)+4-C(g,h)$ with the values at
sampled columns of row $g$. A tie or improvement from a sampled
active column puts its quotient difference within three of its
center, since the difference never exceeds its center. Thus the
coordinate was included in the union of sampled free edges.
An inactive column uses zero before subtracting its center and
cannot tie the winning value, which is at least $X_g(k)+1$.
In the reverse direction use $-X_g(k)$ only for active free
left coordinates, assigning $-N-8$ otherwise. The winning value
after subtracting $C(g,h)$ is at least $-X_h(k)-3$. A tie or
improvement again implies a difference within three of the
sampled center. The exclusion of covered left coordinates is needed
for that implication. The two correction lists have at most $Bw$
entries each. Outside these lists strict records are required on
both sides.

\subsection{Finding the samples}
In either orientation the test has form
$Y_h(k)-C(g,h)>Y_b(k)-C(g,b)$, with indices transposed in
the reverse case. Start a phase with a set of pending columns
per row and all $D'$ coordinates live on each of them. At each
step sample one pending column per row or skip. Delete entries
failing strict comparison with the sample.

\begin{lemma}\label{lem:library}
Use $8r$ phases of $w$ steps. At each step a common library
of $P_0=t^{16}$ columns suffices to leave at most $2G^2/t^8$
pairs without a phase giving at most $8D'/w$ surviving entries.
\end{lemma}
\begin{proof}
In a row with $e>0$ pending columns write $T_0=eD'$ and let
$m'$ be the total live count. For choice $b$ count the losses
$\ell_b$ at coordinates live at both the tested column and $b$.
If $a_k$ columns are live at $k$, ordering their values gives
$2\sum_b\ell_b\ge\sum_k a_k^2\ge(m')^2/D'$.
Call a choice good when $4T_0\ell_b\ge(m')^2$. Bad choices
contribute at most $(m')^2/(4D')$ in total, and
$\ell_b\le T_0$. Hence at least $(m')^2/(4D'T_0)$ are good.

Before step $a$, starting at zero, aim for $(a+4)m'\le4T_0$.
If $(a+5)m'>4T_0$, at least $e/(a+5)^2$ choices are good,
and any one gives $(a+5)\ell_b\ge m'$, maintaining the target.
Otherwise even a skip works. Cover rows by their good columns
greedily. As in Section~\ref{sec:anchors}, at most $G^2/P_0$
good incidences remain uncovered. Thus rows newly missing the
target represent at most $(w+4)^2G^2/P_0$ pairs per step.
A row meeting the final target has at most half its columns
above $8D'/w$. Carry just the overfull columns into the next
phase. The pending count therefore satisfies
\[
 R_{j+1}\le R_j/2+w(w+4)^2G^2/P_0.
\]
Iteration gives the claim since $2w(w+4)^2\le t^8$.
\end{proof}

Back up the remaining pairs in either direction as before.
To address a record list by column, sort by $Y_b-Y_h$ for each
library slot, step, phase and $h$. The comparison selects a
prefix. Round it up to a bucket boundary of width $D'/w^2$,
using the first bucket even for the empty prefix. Each step
adds at most one bucket. The slot or skip and bucket choices
for all steps have at most
$((P_0+1)w^2)^w\le t^{19w}\le Z^{19}$ patterns.
Tabulate their intersections by phase and column, truncating at
$9D'/w$. On a successful phase this loses nothing. The row
determines the corrections and the pair determines the phase
and pattern. There is no sample loop at query time.

On an intermediate level take the records restricted to the first
$D_s$ coordinates. Their individual length bound is
$9D_s/w=72Bt4^s$. The third list consists of coordinates of keys in
the specified block, hence has size at most $B\rho_s$. Index the
intersection with each of the four shifts. The list on the block
side is the first list. Denote the first and second labels by $X,Y$
respectively. To implement the dictionary test $Y+c=X$
use the original labels when this is the right endpoint and
$N-1-X_g,N-1-X_h$ when it is the left endpoint. Substitution
gives exactly the required equation in both orientations.
The physical left list is restricted to free coordinates. Thus
there are at most $B$ hits even before imposing the third list.
For an endpoint at fine cut $a$, a filter slot stores
$\lfloor a/\rho_s\rfloor$ and one bit selecting this block or its
predecessor. On a right boundary the predecessor supplies the
keys but the current endpoint supplies the labels. This is valid
even at an anchor boundary, because $\rho_s\mid M$. For a fixed side and shift number the endpoint and opposite
anchor determine the route. The eight dictionaries include unused slots.
At level $u$ the two record lists have length at most $9Bt$
each and are searched without a block restriction. Additionally
test the block itself, of length at most $Bw$, against all $U$
coordinates by the short scan below. Thus a block winner of
arbitrary palette rank and an unrestricted winner of rank below
$D$ are both covered.

\section{Packed intersection and deterministic choices}\label{sec:filters}
There are three searches. Correction lists and last-level blocks
use a single packed pass. Two lists on the last level use several
passes. Earlier layers have longer lists, but a smaller block lets
us skip the expensive initial passes. We prove bounds on the total
work even for a call whose returned score need only be a lower
bound. Whenever a candidate survives we can score it by its true
prefix difference. Extra candidates can never inflate the answer.

\subsection{Two counting estimates}
To test shifted labels modulo a short integer use the choices
$Z^2/2\le m'<Z^2$. A nonzero discrepancy of magnitude $a<2N$
has at most $K_0$ divisors, where $t^4K_0\le Z^2/2$. Indeed for
$k=32f$ its divisor count to power $k$ is at most
$(2k^k)^{2^k}a$. For prime powers $p^e$ use
$(e+1)^k\le p^e$ if $p\ge2^k$ and otherwise
$(e+1)^k\le 2k^k2^e$, by $j\le k2^{\lfloor j/k\rfloor}$
at $j=e+1$. There are at most $2^k$ small primes.
By \eqref{eq:cut} the fixed prefactor is at most $t$, and
$L<2ft$. Taking roots gives the claimed bound. Thus the mean
number of spurious equalities over all $U\le Bt^4$ coordinates
is at most $B$.

For $a$-bit tokens multiply by a seed modulo $2^{2a}$ and keep
the top $p$ bits, $p\le a$. Two different tokens collide for at
most a $6/2^p$ fraction of seeds. Indeed if their difference
has 2-adic valuation $j<a$, its product is uniform on multiples
of $2^j$. Equal prefixes put the difference within $2^{2a-p}$
of zero on the circle. Counting those multiples gives the bound.
Averages here are finite counting arguments. All selected choices
are deterministic.

\subsection{The short scan}
For each pair and shift choose a modulus minimizing spurious
matches, then a seed minimizing unequal-residue collisions on
$2t$-bit residues with $4r$ output bits. The latter contribute
at most $6U/t^4\le6B$. Disable covered left coordinates by
a separate reply. Hence at most $8B$ positions pass on the
whole palette, including at most $B$ free edges.

Use $2B$ chunks of length $t^3w/2$ and merge adjacent chunks.
Keep sorted coordinate offsets in pieces of $w$ slots, the last
possibly short. In a chunk of length $wR'$ store the length,
the low digits modulo $R'$ and the nondecreasing high digits
marked at ordinal plus digit in $2w$ bits, padding by digit $w$.
Here $R'\le t^3$. There are at most
$(w+1)2^{2w}t^{3w}\le Z^6$ codes and $2^{(4r+1)w}\le Z^5$
reply vectors. Tabulate replies by anchor, modulus, shift residue,
seed, chunk and code. A transition takes a side bit, a code,
both reply vectors and the previous partial piece. It keeps
equal replies, translates offsets from the second chunk,
appends and flushes full pieces. Flush the remainder after
the pair of chunks. Output remains sorted. With two directory
words per chunk the length is at most three times the number
of chunks plus the item count divided by capacity. Thus $32B$
words per short list suffice. The table of transitions uses
at most $8Z^{22}$ words and the two reply tables have at most
$2GQZ^{14}$ entries. Including decoding and directories fits
$GQZ^{25}$. Processing input, output and the final individual
scores takes $O(B)$ time.

\subsection{Longer lists}
Write $d=2s$ for an intermediate level, $\zeta_i=2^{\lceil i/2\rceil}$.
The first two lists have lengths at most $72Bt2^d$ and
the filter at most $Bt/\zeta_d$. The two-list case uses $d=0$
and no filter. Split the universe into $B/t$ sections of
$t^5$ coordinates, padding beyond $U$. A token is a local
coordinate and a reduced label, in $3t$ bits. The second label
includes the shift before reduction. We will ensure at most
$8B$ exact token matches across sections before filtering.

In one section write $l_1,l_2,x$ for the three sizes and $h$
for the first two lists' match count. Round the larger of
$l_1,l_2$ up to the next strictly larger power of two, with
minimum $t^2$, obtaining $m$. Likewise obtain $m_f$ from $x$.
Thus $m\le t^2+2l_1+2l_2$, $m_f\le t^2+2x$. Use a common
seed in the section. Let $h_i$ retain $\lgx m+2i$ bits of the
multiplication result, $0\le i\le r$. Pad the first list to
$m$ entries, sort by full product residue with ties broken by
index, and assign a token of rank $j$ to slot $j+h_0$ in
$[0,2m)$. Only original entries are occupied. Between slots
$u<v$ assigned this way,
\[
 0\le h_i(v)-h_i(u)\le 2^{2i}(v-u),
\]
since the difference is less than $2^{2i}$ times one plus
the difference at resolution zero. Extend to gaps by taking
the maximum of zero and all
$h_i(v)-2^{2i}\max(0,v-u)$ over assigned slots $v$.
This preserves both inequalities and all assigned values.

At pass $i$ keep slots whose projection occurs on the second
list. A true match always passes. Use chunks of $t2^i$ slots
and capacity $a_i=t/\zeta_i$, through final format $r+1$.
There are $n_i=2m/(t2^i)$ chunks. Low digits in radix $2^i$,
unary high digits and length give at most $Z^5$ codes, since
$ia_i\le2t$. As before, merge two chunks. The carry and one
input piece yield at most two full output pieces because
$a_i\le2a_{i+1}$. Score all final slots individually.

Two table reads give the membership bits of a piece. The first
encodes its projections relative to the chunk start. Sort the
decoded offsets with deterministic ties and add ordinal to each
difference. The result is strictly increasing below $4t2^{3i}$
by the slot inequality (even padded offsets can be bounded by
$3t2^i$). Low digits use $(2+3i)a_i\le6t$ bits. With unary
high digits, length and base this fits $Z^{10}$ codes. The
second table uses the original piece and this code, inverts
the permutation, and returns the membership bits. The second
table can thus be shared without seeing the first list.
For fixed exponent and seed the transition needs at most
$Z^{13}$ words, the second response $Z^{15}$ and the first
at most $Z\cdot Z^5$ per pass. With the slot map, initial
stream and decoding this fits $Z^{17}$ per section. Including
at most $5r+1$ exponent choices and $Z^6$ seeds fits $Z^{25}$.

\subsection{Initializing the delayed passes}
For the three-list case retain first-list slots whose projections
to $\lgx m_f+2d$ bits occur in the filter. This uses the same
seed, so the projected values $v(u)$ are nondecreasing in slot
order. Fill gaps with the preceding value or zero and extend
to the final boundary. This initialization retains every genuine
three-way match.

Set $H'=m_f2^{2d}$. Store marked filter projections in $t$-bit
pages with page prefix counts. A shared population count table
gives $w(v)$, the number of marks strictly below $v$. For each
index from zero through $j(H')$, where
\[
 j(v)=\lfloor v/(4t2^{3d})\rfloor+\lfloor w(v)/a_d\rfloor,
\]
keep one descriptor of its marked values. Both terms are
nondecreasing. Each descriptor therefore has at most $a_d$
marks in one interval of length $4t2^{3d}$ and fits the previous
$Z^{10}$ format. Their number $c'$ satisfies
$c't\le m_f+\zeta_d x+t$. Including pages, exponent and directory
uses at most $16\cdot 2^{2d}(t^2+x)/t$ words plus a directory
word per section, hence at most $33B2^{2d}$ per filter.

For each chunk with boundaries $u,u'$ visit indices from
$j(v(u))$ through $j(v(u'))$ inclusive. The total visits
telescope to at most $n_d+c'$. A table of the first list,
indexed by chunk, partial piece and descriptor, appends all
occupied offsets in that chunk with these marked values.
Monotonicity gives sorted concatenation with no duplicates.
Reserve $2+t2^d$ cells per entry but read only the control
fields and completed pieces. Flush the last partial piece.
The resulting stream starts pass $d$ exactly as required.
With at most $Z$ chunks this table fits $Z^{18}$ words.
Allowing both exponents and seeds gives $Z^{27}$ per section
including the preceding response tables.

\subsection{Charging the passes}
Let $U_d$ count initial survivors, and $U_{i+1}$ count first
items with any matching second projection at pass $i$, even
if previously removed. Averaging over seeds gives
\[
 \mathbb E U_d\le x+6l_1/2^{2d},\qquad
 \mathbb E U_{i+1}\le h+6m/2^{2i}.
\]
The first inequality uses $x\le m_f$ and distinct coordinates.
Without the filter use $U_0=2m$. A section's work is bounded
by a constant times the following integer divided by $t$,
with $c'=0$ for the two-list case.
\[
 256t+(2+r-d+n_d+c')t+
 \sum_{i=d}^{r+1}(3n_i t+\zeta_i U_i)+tU_{r+1}.
\]
Indeed the summands bound every stream, and the final term
pays for decoding and scoring. Its mean is
$O(t^2+m/2^d+m_f+\zeta_d x+th)$ by geometric summation, since
$\sum_{i\ge d}\zeta_i/2^{2i}=O(2^{-d})$ and
$\sum_{i\le r+1}\zeta_i=O(\sqrt t)$. Summing over sections
gives $O(Bt)$ since $\sum m\le289Bt2^d$, $\sum m_f\le3Bt$,
$\sum x\le Bt/\zeta_d$ and $\sum h\le8B$.
For two lists the modulus can be selected as in the short
scan, and a single seed minimizing the total over sections
suffices for the pair. In this case one may omit filter terms
and use $128t+8m$ for the initial overhead. The same geometric
estimate applies. Tables use the reduced shift and seed
as indices. The three-list case needs one representation per
filter despite many requests.

\subsection{Sharing choices across requests}
\begin{lemma}\label{lem:balance}
Suppose $R'$ rows have costs $y_{ij}(a)\in[0,H_1]$ in each
of $b'$ rounds, for a common finite menu of choices. There is
a deterministic sequence of choices with total cost in every
row $i$ less than
$\lambda C_1+4(T_i+b')$, where $T_i$ is its sum of round means,
$C_1=4(H_1+1)$ and $2^\lambda>R'(1+3b')$.
\end{lemma}
\begin{proof}
Keep $x_i$ initially zero and weights $w(x)=2^{\lfloor x/C_1\rfloor}$.
Minimize the weighted sum of costs in the round. Write $e$ for
one plus the floor of a row's round mean. Update that row by
$x'=\max(0,x-4e)+y$. The forward unit differences of
$\phi(x)=w(x)(C_1+x\bmod C_1)$ are $w(x)$. Hence
\[
 \phi(x')+2w(x)e\le\phi(x)+2w(x)y+3C_1.
\]
Moving left $4e\le C_1$ saves at least $2w(x)e$ unless clipped,
when $w(x)=1$. Moving right costs at most $2w(x)y$.
By averaging, the weighted cost is at most the weighted sum
of the $e$'s. Total potential after $j$ rounds is at most
$R'C_1(1+3j)$, so $x_i<\lambda C_1$. Sum $x'+4e\ge x+y$.
\end{proof}

Use $R'=QG$ rows per dictionary, rounds the $B/t$ sections
and $H_1=Z^4$. A constant multiple of $L$ suffices for
$\lambda$ with $\lambda C_1\le B$. First charge spurious
equalities over all section coordinates and choose moduli.
The first counting estimate gives at most $B$ in total mean,
hence fewer than $6B$ spurious matches in any valid row.
This ensures $\sum h\le8B$. Next use the displayed stream
charge to choose seeds. The local charge is at most $Z^4$
since the number of passes is at most $Z$, $m,m_f\le2t^5$,
$c'\le3Z$ and each stream term is at most $4Z^2$.
The lemma gives $O(Bt)$ simultaneously for the valid rows.
Unused rows can use bounded padded inputs. Store two fields
per section and four per request. For the second list tabulate
every shift below $Z^4$ and select by the shift modulo the
product of this and the next modulus. This also implements
padding that looks at the next section, with one extra modulus
for the sentinel. No request-specific filter copies are needed.

We have proved the two block guarantees. Indeed an unhandled
winner is either a correction or in both record lists. In an
intermediate layer it also belongs to the specified filter.
Equation~\eqref{eq:edge} makes it pass for one shift. On the last
layer the separate block scan and the unrestricted search
cover the two alternatives. Taking the best actual score,
then applying Lemmas~\ref{lem:three}, \ref{lem:pick} and
\ref{lem:fringe}, gives an exact answer.

\section{Direct construction and the space bound}\label{sec:build}

\subsection{Counting the tables}
For each $s$, charge storage in multiples of $W_s=W/2^s$.
The following inequalities describe the accounting in
\lean{Band.Params}. They include the data needed for access.
\begin{itemize}
\item The path uses six cells per group with
$F_s(q_s/t)2^s=W$. The shared selector term is at most $W_s$,
since $2^{2t}t^2\le W$ and $2^s\le t$.
This gives at most $7W_s$ including a copy of the selectors.
\item A scheduled dictionary has $QG$ requests, one per fine
endpoint and opposite anchor. Write $A_0$ for the number of
phase, pattern and anchor triples used for large lists. With
$Z=2^t$, its size bound is
\[
 4QG+2B+2A_0BZ^{31}+2q_s\,33B\,2^{4s}.
\]
The $Z^{31}$ accounts for a section table and $Z^4$ possible
shifts. We have $A_0\le G Z^{20}$ by the phase and pattern
bounds, so $A_0BZ^{31}\le GQZ^{51}\le W/t$.
Also $QG,B\le W/t$, hence the first three terms cost at most $8W_s$.
For the last term $2^{5s}\le\rho_s$ follows from $6s\le r$.
After multiplication by $2^s$ the result is at most $66QB\le66W$.
Thus \lean{area_one} gives $74W_s$ per dictionary.
\item The other intermediate costs in \lean{strip_space} are
bounded by $W_s$ for the rapid menu, $W_s$ for the packed
scan table, $33W_s$ for each of two correction structures,
$6W_s$ for the dense data and $8W_s$ for the exceptions.
Indeed the rapid lists use $GB$ cells. Each correction
structure stores $32B$ cells per phase and anchor plus its
pair directory. These fit by $GQZ^{60}\le W$ and $8r\le Z$.
Ranks, inverse ranks and tags use at most $3ZGU$ cells,
besides the products of Lemma~\ref{lem:product}.
The exception count is detailed below.
Combining with eight dictionaries and the path gives at most
$700W_s$. The last level uses $7W_u$ for its path, at most
$32W_u$ for block lists by $2^u\le\rho_u$, and at most $96W_u$
for the shared procedure. Here the two-list tables, even
with copies for shifts, use at most $GQZ^{53}\le W/t$, since
there are at most $GZ^{20}$ lists per side, at most $B$ sections,
$Z^{25}$ cells per section and at most $Z^4$ shifts.
The resulting $135W_u$ is smaller
than the common allowance.
\end{itemize}
Since $\sum_{s=0}^u2^{-s}\le2$ and $u+1\le W$, the offset table
and all layers take at most $1401W$. This is \lean{stack_space}.
The header allowance is $4096(L+1)^3\le W$.
For instance $L\le Z$, $Z\ge16$ and $Z^{1024}\le B\le W$ suffice.
Also $p=UQ/t^4\le W$ by $U\le Bt^4$ and $N\le W$,
$U\le W$ and $2^tt\le W$.
A conservative allowance for the full board includes $5n$ position cells and a fine path of size
at most $7W$. Adding these terms and the jump directory gives at
most $17n+1450W$ cells, the bound in \lean{Band.Params.space}.
This count is an upper bound for the logical tables. The program
uses the fine rise rows of Section~\ref{sec:fine} separately and
keeps just the keys, prefix directory and stack in the second
image. It places five fields ($\lgx Q,b,r,v$, image length)
starting at $128n$, followed by two words per logical cell for
magnitude and sign. Thus even allowing the preceding gap the
end is at most $128n+5+2(17n+1450W)\le16384n$.
All addresses below $16384n$ are charged, including padding.

\subsection{Order of construction}
Here we show that the tables can be written in $O(nQ)$ time
and $O(n)$ total working storage. Recall $Q=N/B$, $WU=NQ$,
$GQZ^{60}\le W$ and $Z^{1024}\le B$. We give extra details for
operations where independent computation of the entries would
be too expensive.

\paragraph{Fine rows, palette and paths.}
The radix passes and row scans take $O(nL+nQ)$ time. Obtain
the palette by ordering distinct representatives by counts.
A stable sort with word digits suffices. A prefix count at any
requested cut can now be computed by binary search in an
occurrence list. The monotone sequence for the four refinements
therefore has random access, including the mass of preceding
rows by a cumulative table. Write sampled entries and the three
fields per mass unit by binary search for the owner and a scan
of its $t$ positions. The table of bit counts can be filled
by scanning each possible mask. This takes $O(WZ^{10})$
time and $O(W)$ storage. Subsequent constructions read these
tables in constant time.

For one path threshold $a$ and each position $p$, use its ordinal
to find the end just after the $a$th copy of $A[p]$ starting at
$p$, or $n+1$ if absent. Suffix minima give the earliest end
from every start. Indeed any attaining key has a first occurrence
at or after that start, and every finite witness is sufficient.
Take minima over windows doubling in size for $L$ rounds with
two arrays. Round up to a cut, using the sentinel for failure.
Encode the groups by scans and cumulative offsets. At level $s$
this costs
\[
 O\bigl(N+F_s(N(L+1)+(q_s/t)Z^4)\bigr).
\]
The last term allows for filling even the low-part fields by
repeated scans. The selector table can be filled in $O(N)$.
Multiplication by $2^s$ still gives $O(nQ)$, since
$F_s2^st\le Q$, $L+1=O(t)$ and $F_s(q_s/t)2^s=W$.

\paragraph{Building products.}
We justify a budget of $O(UW/Z^{512})$ per product.
Use the notation of Lemma~\ref{lem:product} and put
$T_0=2^{(X+Y+1)d}$. The unit formula gives
$3(X+Y+1)d\le\lgx U$, hence $T_0^2 2^K\le U$.
For body length $S_0$, the estimates
\[
 Q T_0^2 Z^{500}\le W/Z^{512},\qquad
 S_0 Z^{500}\le W/Z^{512}
\]
follow from $QU\le Q^2\le WZ^4$, $S_0\le3Q^2/2^K$
and $2^K\ge Z^{1024}$. For the packet arrays, stream the
raw chunks, at most $U$ cells each, with total volume $QU$
per side. For each mask apply its maps successively in buffers.
The map dimensions are fixed, the parity map contracts, and
mixed-radix address computation and loop overhead fit
$O(Z^5)$ per original slot per mask. Thus these arrays cost
$O(QU2^K Z^5)$, within budget since $2^K\le T_0$.
Clear unused slots, including the ends of strides beyond the
actual tensor output.

For the stored products accumulate all entries in parallel
arrays, one inner coordinate at a time, for $U$ rounds.
A shorter dot product uses zero for missing terms. In a round
tabulate each factor's transformed coordinate for every depth,
path label and remaining row. There are at most $(d+1)T_0 Q$
slots per side. Indeed the label radix is $R_0\le2^{X+Y+1}$.
For a path of length $j$ expand the linear form on
$(2R)^j$ or $(2S)^j$ inputs, at most $T_0$. Each coefficient
is a product of the local coefficients read from the path digits.
Thus $O(T_0 Z^5)$ work per slot suffices. For each output cell
descend by subtree lengths to find its path and two row indices,
read the two samples and add their product. The depth and
size grid require only $O((d+1)^3)$ operations per search.
Both steps together fit $O(W/Z^{512})$ per round by the two
estimates above. Only one round of samples and the running
output are kept. Summing over $Z^{322}$ products costs
$O(UW/Z^{190})$ with linear workspace.

\paragraph{Selecting lists and filling dictionaries.}
The following common budget per level, excluding the exception
answers, is useful.
\[
                    O(GQ B Z^{62}).
\]
It includes the products, since $UW=NQ=GQBZ^{64}$.
We detail how to avoid an extra factor $G$ in this budget.

\begin{enumerate}
\item Store centers by scanning coordinates for each anchor
pair. A greedy reference step counts gains by a scan over
$G^2U$ triples, testing earlier tags or references. The repeated
scans and the $ZG$ sorts of $U$ signed differences cost
$O(G^2U Z^4+ZGU(L+1)^2)$. Keep the centers, tags and sorted
orders, never the full relation.
\item For a phase step in a given row and coordinate, regenerate
which columns are live by checking the previous samples.
Sort the live columns by value. For each column the end of
its tie group gives exactly the loss contribution at this
coordinate. Add into one counter per column. This computes all
good choices by $G$-element sorts, avoiding a scan of all pairs
of columns for each coordinate. Save the $G^2$ good-choice bits
and greedily cover rows by repeated scans. Even allowing $Z^9$
work per triple for live tests, sorting and rank searches,
and $Z^4$ steps including repetitions of the greedy scans,
$O(G^2U Z^{13})$ suffices. The phase and sample histories need
$O(G^2 Z^4)$ words. Bucket orders and record lists can be
generated by sorting once per library slot and intersecting
the prefixes for each pattern. There are at most $G Z^{20}$
column, phase and pattern combinations. Computing and keeping
their membership arrays costs $O(G U Z^{26})$ time and
$O(G U Z^{20})$ words, allowing $w$ tests per coordinate and
the separate sorts. For a request, the rounded bucket number
is obtained by searching a sorted difference list.
\item For the simultaneous choices scan one section and
one alternative at a time. Accumulate weighted totals and
row means, then rescan the chosen alternative to update the
states. There are $QG$ requests per dictionary, $B/t$
sections and at most $Z^2+Z^6$ alternatives per section.
All section costs can be computed directly from the lists.
Compare each local token against the other list
for each projection length and count distinct filter values
by checking earlier positions. A section has at most $t^5$
coordinates. Even recomputing projections and ranks in nested
scans takes $O(Z^{20})$ operations per alternative per request.
A scan over $2t^5$ entries, repeated a fixed number of times
for pair comparisons, sorting, lookup of the filter by prefix
counts, and $r+1$ resolutions suffices. Only the $O(QG)$
row states and one section's work arrays are needed. The
two-list and short-scan choices have only $G^2$ pairs and
can use the same direct counting over the palette.
\item Construct the packed tables by enumerating fields in
address order, including unused fields with the specified
padding. Decoding, sorting offsets, projecting, testing
membership and re-encoding can all be done by scalar loops
on the local section. For example, build the sorted slot
array once for each exponent and seed, then form each
descriptor reply by comparing its at most $t$ entries with
the at most $2t^5$ local slots. For the filter continuation
scan the chunk and append to a partial piece. One can even
regenerate slot ranks by direct comparison and use a linear
scan per rank. The number of operations per field is bounded
by a fixed polynomial in $t$ (and $L\le t^2$), hence by
$O(Z)$ with an absolute constant. All retained fields together
take $O(W)$ words. Explicit local work arrays of polynomial
size in $t$ fit in $O(W)$. Padding a transient array out to
the $UQ$ prefix matrix or to all triples would be too large.
The generator instead reads the compressed prefix directory
and works one table at a time.
\end{enumerate}

For these estimates use $U\le BZ^4$, $G\le Q$ and $GQZ^{60}\le W$.
They also bound the temporary arrays by $O(W)$.
For exceptions the number of fine slots for the free-count test
is at most $Q^2 U/(ZB)\le W/t$ by $t^9\le Z$. Each direction
of sampling contributes at most $2Q^2/t^8\le2W/t$. With
directories, $8W/t$ suffices. Scan $U$ coordinates per stored
answer. Thus including exceptions the level budget is
\[
 O(GQB Z^{62}+8UW/t).
\]
Multiplying by $2^s\le t$ leaves $O(nQ)$, so summing all
levels costs $O(nQ)$ without a factor for their number.
The index, one current layer and reusable work tables all fit
in linear space. This proves the direct construction estimates.

\section{Finite programs and verification}\label{sec:ram}
\subsection{Word arithmetic}
We describe how the estimates apply to the stated machine.
A parameter such as $2^t$ is formed by shifts on the large branch.
Lengths and masks are computed by counted loops, or supplied
in the index. Widths, exponents, offsets, table sizes and loop
bounds used for addressing must be exact. The program uses
nonnegative comparisons before subtracting where a truncated
difference is required. For signed order statistics one can
add a common bias and use unsigned order. Multiplication for
hashing needs only $6t$ low bits. Products of adjacent moduli
are below $Z^4$. The weights in Lemma~\ref{lem:balance}
are at most $QG(1+3B/t)$ and every trial total at most
$QG(1+3B/t)C_1$. Good-choice tests involve counts at most
$GU$ and products bounded by $4(GU)^2$. None of these require
a table indexed by a full input key.

For integer linear forms the code computes in the residue ring
modulo $2^{20L}$. Addition, subtraction and multiplication commute
with reduction. Only the points where the code interprets a
residue as an ordered integer need a recovery bound. Each peel
has absolute coefficient sum at most $6\kappa$ per form, so the
amplification over depth $d$ is at most $U^3$ by
$(X+Y+1)d\le\lgx U$. A parity introduces at most the extra
factor $R_0^{h_0}$ per axis, hence at most $U$ in all.
The stored products are bounded by $U(U^3)^2=U^7$ and the
parity cells by $U^4$. Both fit strictly below half the modulus.
For negative values recover the magnitude by modular negation
and store the sign separately. Keys are copied as unsigned
magnitudes even when the high bit is set. A final Boolean
product entry is in $[0,U]$, so positivity is tested exactly.
This permits modular intermediate sums without assuming that
every formal integer expression fits in a signed word.

\subsection{Instruction and storage accounting}
The mechanization uses fixed code fragments. A scalar computation
produces a word in a register. A writer produces an array, with
a separate bound for temporary addresses. Each specification
quantifies over the inputs to the same code. In a composition
the second fragment uses renamed spare registers and relocated
branches. A counted loop keeps its counter and bound, executes
a fixed body, and pays for comparison, advancement and branching.
Thus a family of $m$ iterations with costs $T_i$ has cost
$O(1+m+\sum_{i<m}T_i)$. A cached intermediate table is placed
in the available interval, followed by the scratch for its
consumer. Sequential independent calls reuse that interval.
These are proofs about the underlying instruction traces
(\lean{Goes}, \lean{Eval}, \lean{Writes}), including accesses
on loads. The proof checks word bounds where the operations
are introduced. Only fixed program text and fixed registers
are outside the variable data address budget.

The large constructor uses a layer work allowance $2^{58}W$
and a surrounding work allowance $2^{63}n$. Including placement,
input and retained data, the direct assembly before final
clearing is confined below $2^{64}n$, which fits on this branch.
For queries the product traversal uses a size grid and
temporary vectors. The program enumerates leaves by rank.
At a node, the numbers of leaves under the private child and
each shared child determine the next digit of the path and the
new local rank. The offset, sign, two endpoint indices and
path code can be updated in registers, with no recursion stack. The grid
has $O((d+1)^2)$ entries with the product depth of
Lemma~\ref{lem:product}. Even recomputing this grid and
traversing a path per leaf costs only a polynomial in $L$ per
leaf, absorbed by the $2^{-210\tau}$ estimate above.
For clarity, \lean{AG.probe_budget} allows a factor $Z^{697}$
on the product time estimate in its instruction simulation.
The exponent budget is exactly $322+697+1+4=1024$, using the
number of products, $K+1\le Z$ and $U\le BZ^4$. Hence the
entire computation still takes $O(B)$ instructions. The two
leaf buffers fit in the corresponding time bound by counting
the tensor entries and the output vectors.
The list procedures use consecutive input and output buffers.
Their total lengths are bounded by the stream charges. These
two kinds of scratch can overlap in time-disjoint calls.
The proof uses the maximum of the product allowance and
$682000000000 B$ for the list procedures, and checks that
adding the prefix length stays below the word limit. A call
preserves the entire prefix at each step and clears the scratch
it used before returning. The clearing cost is included.

\paragraph{Cutoff and initialization.}
The length test uses $H-1$ successive shifts by one of a copy
of $n$. This has a fixed cost even when $H$ itself exceeds the
word limit. For $L<H$ the program uses the finite
occurrence-list and block index of \lean{Concrete}, with a
$32n$-word prefix and addresses below $128n$. For completeness,
put $g=\lfloor(L+\lfloor\lgx L\rfloor)/2\rfloor$, $s=2^g$
and use block length $N/s$. Sample every $s$th key in sorted
order starting at zero, with padding. Every key of multiplicity
at least $s$ is sampled because its run of sorted ranks contains
a multiple of $s$. Store prefix counts at cuts for these keys
in $N$ cells. From each starting cut also store the nondecreasing
row of peaks capped at $s$, encoding the $j$th value by a mark
at $j$ plus that value. A $2s$-bit row with cumulative ranks
every $L$ bits uses at most $2(\lfloor 2s/L\rfloor+1)$ cells.
Each of the two arrays over all rows fits $6n$ cells since
$s^2\le NL$ and $s\le N$. The occurrence lists take $5n$ cells
as before. Sweeps from each cut generate the rows. A query
compares the best sampled frequency with the capped value.
If the latter is larger it equals the true peak, since a higher
peak would have been sampled. A winner then occurs in the last
block of the first attaining prefix. Test that block by occurrence
ordinals and finish by Lemma~\ref{lem:fringe}. With an empty
interior just use the two scans. This branch is verified by
\lean{AG.init_run} and the short-query proof.
Use natural subtraction and integer logarithm zero at zero
in the formula for $B$, with $r=\lfloor\lgx\lfloor L/f\rfloor\rfloor$.
Since $B>0$, the finitely many lengths below the cutoff
can be absorbed into the absolute constants.
Construction on either branch finishes by clearing from prefix
length $h$ through $\min(C'h,2^{20L}-1)$ for a fixed sufficiently
large $C'$. Beyond this range memory was initially zero and
was never touched. The additional $O(n)$ cost fits because
$B\le2n$. The length header counts as one further word.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
Construction takes $O(n^2/B)$ time and linear peak and
retained space. Both branches return an exact mode in $O(B)$ time
and restore the memory. By induction the same guarantee applies
after any history of answers. The two-sided estimate on $B$
follows from Lemma~\ref{lem:scale} with finite adjustment below
the cutoff.
\end{proof}

\subsection{What is checked}
The Lean theorem \lean{RangeMode.AG.range_mode} in
\lean{RangeMode/AgRangeMode.lean} quantifies over the two
programs and positive constants before the input. For preparation
time $P$ and per-call budget $T=cB$ it proves the finite inequalities
\[
 PB\le Cn^2,\qquad nJ\le RB^2L^4,\qquad T^2L^4\le RnJ.
\]
Here $R$ is an absolute constant. The address bound during
preparation is $Cn$. The bounds for an individual query and
for every finite dialogue are stated separately. A policy is
a function from prior answers, newest first, to a legal interval.
\lean{AG.ordinary_assembler} combines the direct path and voting
writers. \lean{AG.ordinary_online} supplies the uniform constructor
including cleanup. The final theorem uses these proofs with
\lean{AG.scale_bounds}. There is no assumed preprocessing oracle.

Use Lean 4.24.0 and Python 3.10 or later.
From the project directory run
\lean{bash lean/verify.sh --full}
to build and audit the proof.
Run \lean{bash verification/test.sh} for separate small tests
of the instruction sequences, packing, scheduling and padding.
The tests use direct counting, reduced cutoffs and a reference
answer at the saturated interface. No full-size listing is
extracted. The very large constants preclude a practical claim.
The theorem leaves open a fixed exponent saving in query time
and gives no sub-$n^{3/2}$ construction bound.

\end{document}